\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Critical droplets on the hypercube and tilted isoperimetry on grids},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}

\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\boxp}{\mathbin{\square}}
\newcommand{\mG}{\mathcal G}

\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}

\newcommand{\ab}{\operatorname{ab}}
\newcommand{\bw}{\operatorname{bw}}
\newcommand{\pw}{\operatorname{pw}}

\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\mS}{\mathcal S}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Critical droplets on the hypercube and\\
tilted isoperimetry on grids\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 3 January 2027
\end{center}

\noindent\textbf{Abstract.}
We determine the critical sizes and gates for Widom--Rowlinson dynamics on every hypercube, answering Questions 6.5 and 6.6 of den Hollander, Nardi and Taati. At bias $\alpha=p/q$ in lowest terms, $0<\alpha<1$, there are exactly $2^{\lfloor d/(2q+p)\rfloor}$ critical sizes in dimension $d$. We count the transitions at each gate and obtain the sharp mean crossover time and the law of repeated crossings, including ties with arbitrary subpower corrections to the rates. The size formula follows from a separation of the rank and the vertex boundary in a product of paths into functions of suffix sums. This also gives the bandwidth and pathwidth of grids of unequal side lengths. A parity reduction gives the one-sided neighborhood profile and the antibandwidth of products of even cycles. We also determine the antibandwidth of all generalized prisms and rectangular tori, resolving the three cases posed by Liu, Wang and Chang.

\section{Critical sizes and crossover times}\label{sec:intro}

At the start of a crossover, one species occupies every site. A particle of the other species can enter only after all incompatible sites have been cleared. A small cluster is expensive to create, but as it grows the incoming species gains the advantage of its higher activity. The balance between these two effects can turn more than once. In dimension five, at activity ratio $\lambda^{1/2}$, the fourth and the eighth arrivals on an optimal growth path are equally costly on the logarithmic scale. There are three times as many ways through the second gate as through the first. After the first crossing, the limiting probability that the next crossing is forward is $3/4$.

We study the continuous-time process on the $d$-cube $Q_d=\{0,1\}^d$, $d\ge1$, with edges at Hamming distance one. Two particles of opposite species may occupy neither the same site nor adjacent sites. At each site, permitted births of the two species have respective rates $\lambda$ and $\bar\lambda$. Each present particle dies at rate one. Throughout the probabilistic results we take
\begin{equation}\label{eq:scale}
  0<\alpha<1,\qquad \beta=1+\alpha,\qquad
  \bar\lambda=\lambda^\beta L(\lambda),\qquad
  \log L(\lambda)=o(\log\lambda)
\end{equation}
as $\lambda\to\infty$ with the graph fixed. Write $u,v$ for the pure fully occupied states in the order of the two rates, and $T_v$ for the first hitting time of $v$.

Equivalently one has the hard-core process on $Q_{d+1}$ with respective rates on its two parity classes $U,V$. Delete an extra coordinate on each class to identify it with $Q_d$. Under this projection the open neighborhood $N(A)\subset U$ of $A\subset V$ is the closed neighborhood of the projected set. The hard-core constraint, that the occupied sites form an independent set, is exactly the two-species constraint above. This correspondence is used in \cite[Section~6.4]{HNT}.

Put $n=2^d$ and define
\begin{equation}\label{eq:profile}
 b(s)=\min_{A\subset V,\ |A|=s}|N(A)|,\quad
 \Delta(s)=b(s)-s,\quad
 g(s)=\Delta(s)-\alpha(s-1),\qquad 0\le s\le n .
\end{equation}
In particular $g(0)=\alpha<d=g(1)$. Write $\Gamma=\max g$ and $\mS=\{s:g(s)=\Gamma\}$. Den Hollander, Nardi and Taati \cite[Questions~6.5 and 6.6]{HNT} asked for the maximizing sizes and the maximum, and for the isoperimetric conditions identifying the gate. They established the logarithmic scale and the exponential limit on cubes, and gave a sharp prefactor theorem under additional hypotheses including a unique critical size. We compute the gates and allow several sizes at full height.

\subsection{All critical sizes}

For $1\le j\le d$ write
\begin{equation}\label{eq:choice}
 y_j=\frac{j}{2+\alpha},\qquad
 r_j\in\{\lceil y_j\rceil-1,\lfloor y_j\rfloor\},\qquad
 B_j(r)=\sum_{0\le h<r}\binom{j-1}{h}.
\end{equation}
Set $r_0=0$. The two choices coincide unless $y_j$ is integral.

\begin{theorem}\label{th:size}
Choose the $r_j$ independently as in \eqref{eq:choice}. Each choice gives one distinct critical size, and these exhaust $\mS$. The size and height are
\begin{equation}\label{eq:height}
 s=1+\sum_{j=1}^{d} B_j(r_j),\qquad
 \Gamma=\sum_{j=1}^{d}\left[\binom{j-1}{r_j}-\alpha B_j(r_j)\right].
\end{equation}
In the order of increasing weight with larger bits first at the first difference, the word at rank $s$, starting at rank one, is
\[
 w_s=(r_d-r_{d-1},r_{d-1}-r_{d-2},\ldots,r_1-r_0).
\]
The size is unique for irrational $\alpha$. For rational $\alpha=p/q$ in lowest terms the number of sizes is $2^{\lfloor d/(2q+p)\rfloor}$.
\end{theorem}

Thus the height, the two extreme sizes and the multiplicity can be evaluated without listing the $2^d$ vertices or even all the ties. The mechanism is the simultaneous optimization of $d$ one-dimensional functions. We prove the more general formula for products of paths in Section~\ref{sec:grid}.

\subsection{Transition counts and the mean}

Write a configuration as $(A,F)$, where $A$ is the occupied part of $V$ and $F$ is the vacant part of $U$. Feasibility means $N(A)\subseteq F$. In particular $u=(\varnothing,\varnothing)$ and $v=(V,U)$. Call $A$ optimal if $|N(A)|=b(|A|)$. For each $s\in\mS$ define the forward gate $\mG_s$ as the set of distinct transitions
\begin{equation}\label{eq:transition}
 (A,N(B)\setminus\{z\})\longrightarrow (A,N(B)),
 \quad
 \begin{gathered}
 A\subset B,\quad |A|=s-1,\quad |B|=s,\\
 A,B\text{ optimal},\qquad z\in N(B)\setminus N(A).
 \end{gathered}
\end{equation}
This is the last removal needed for the arrival at size $s$. Let $m_s=|\mG_s|$.

For $d\ge4$, form $W_s$ by prepending a copy of the first bit to $w_s$. Partition $W_s$ into maximal runs of equal bits. Merge the final run of ones with the run of zeros immediately before it. The merged block has length $t_s$. Write $\mathcal L_s$ for all blocks after this operation, including the final two zeros as a separate block.

\begin{theorem}\label{th:time}
The gate counts are
\begin{equation}\label{eq:gates}
 m_s=\frac{2^{d+1}(d+1)!\,t_s}{\prod_{J\in\mathcal L_s}|J|!}
 \quad (d\ge4).
\end{equation}
For $d=1,2,3$ the respective counts are $2,12,96$. Define
\begin{equation}\label{eq:r}
 R_s=\frac{\lambda^{b(s)-1}}{\bar\lambda^{\,s-1}}
     =\lambda^\Gamma L(\lambda)^{1-s},
 \qquad r(s)=\frac{R_s}{m_s},\qquad \mathcal R=\sum_{s\in\mS}r(s).
\end{equation}
Then
\[
 \E_u T_v\sim\mathcal R,\qquad
 \frac{T_v}{\mathcal R}\ \xrightarrow{\ \mathrm{law}\ }\ \Exp(1).
\]
\end{theorem}

For example, at $d=5$ and $\alpha=1/2$ the words are $00100$ and $10100$. The triples $(s,b(s),m_s)$ are $(4,15,3840)$ and $(8,21,11520)$. Thus
\[
 \E_u T_v\sim \lambda^{19/2}
 \left(\frac{L^{-3}}{3840}+\frac{L^{-7}}{11520}\right).
\]
When $L=1$ the coefficient is $1/2880$. Either term can instead dominate along a subsequence.

\subsection{The order of crossings}

List $\mS=\{s_1<\cdots<s_k\}$ and set $\rho_i=r(s_i)$. Record $+i$ on every forward crossing of $\mG_{s_i}$ and $-i$ on every reverse crossing, up to $T_v$. Keep the entire word, including returns.

\begin{theorem}\label{th:word}
The law of this word starting at $u$ has total variation distance $o(1)$ from the oriented edge word of the following walk on $\{0,\ldots,k\}$. The walk starts at $0$, always goes from $0$ to $1$, stops at $k$, and from $0<i<k$ moves to $i+1$ with probability
\begin{equation}\label{eq:walk}
  \frac{\rho_i}{\rho_i+\rho_{i+1}},
\end{equation}
moving to $i-1$ otherwise. The edge from $i-1$ to $i$ has label $+i$, and the reverse edge has label $-i$. Conditional on any recorded word of positive probability, the actual transition at each specified occurrence is marginally uniform on its oriented gate.
\end{theorem}

The approximating walk itself may depend on $\lambda$. In the five-dimensional example its forward probability at $1$ is $3L^4/(1+3L^4)$. The factor $L^4$ is relevant even though $L$ disappears from the exponent in \eqref{eq:height}.

\subsection{Structure of the proof and applications}

Harper's theorem \cite{Harper} gives one optimal growth path. Counting gates requires control of \emph{every} optimal set at two consecutive sizes. We use a right jump of $b$ to recover the set from its neighborhood. The classification of Räty \cite{Raty} applied to that neighborhood then becomes a single orbit after lifting to the extra coordinate. Counting stabilizers and possible last deletions gives \eqref{eq:gates}. We verify the individual hypotheses of \cite{HNT} in Section~\ref{sec:hyp}.

For ties we separate the state space by cuts depending only on $F$. After removing transitions with strictly higher cost, the gates become individual bridges in a symmetry quotient. This explains both the sum of resistances in \eqref{eq:r} and the repeated crossings in Theorem~\ref{th:word}. Corollary~\ref{cor:clock} gives the joint law of the attempts and the time they consume at the initial state. The probabilistic argument is included to handle ties without a uniqueness hypothesis.

For grids the same rank identity gives a central-coefficient formula for the bandwidth at zero tilt. Billera and Blanco \cite[Section~4]{BB} asked for bounds when the path lengths differ. For even tori we distinguish ordinary vertex neighborhoods from neighborhoods of sets on just one parity class. Removing one binary factor from the usual grid reduction gives the latter profile, at every volume. We apply it to both dynamics and to the maximum possible minimum separation of adjacent labels. For example, the antibandwidth of $P_l\boxp C_{2m}$ is $lm-\min\{l,m\}$. Section~\ref{sec:prisms} treats odd factors and the questions in \cite{LWC}.

\section{Rank and boundary on a grid}\label{sec:grid}

Let $P_m$ have vertices $0,\ldots,m-1$ and edges between consecutive integers. In this section
\[
 G=P_{n_1}\boxp\cdots\boxp P_{n_D},\qquad
 2\le n_1\le\cdots\le n_D,\qquad M_i=n_i-1 ,
\]
where $\boxp$ is the Cartesian product. Use the simplicial order, by increasing coordinate sum and then with the larger entry earlier at the first difference. Write $I_s$ for its first $s$ vertices. The grid isoperimetric theorem of Moghadam and Bollobás and Leader \cite{M,BL}, in the form of \cite[Theorem~2.5]{OS}, says that the closed neighborhood $N_G[I_s]$ has minimum size and is itself an initial segment. Put $\Delta_G(s)=|N_G[I_s]|-s$.

For $[m]_z=1+z+\cdots+z^{m-1}$ set
\begin{equation}\label{eq:gen}
 A_i(z)=[M_i]_z\prod_{j=i+1}^D[n_j]_z,\qquad
 a_i(h)=[z^h]A_i(z),\qquad
 C_i(q)=\sum_{0\le h<q}a_i(h).
\end{equation}
Use zero coefficients outside the support. The first factor in $A_i$ is shorter by one term than the corresponding factor in the layer enumerator.

\begin{proposition}\label{prop:rank}
For a vertex $x$ of rank $s$ put $q_i=x_i+\cdots+x_D$. Then
\begin{equation}\label{eq:separate}
 s-1=\sum_{i=1}^D C_i(q_i),\qquad
 \Delta_G(s)=\sum_{i=1}^D a_i(q_i).
\end{equation}
\end{proposition}

\begin{proof}
Cut at the first coordinate and put $t=x_1$, $q=q_1$, $M=M_1$. The remaining product $P$ has layer sizes $c_j$ and cumulative sizes $F_j=\sum_{h\le j}c_h$. A product of no factors is a single point with zero boundary. In slice $t$, the prefix ends at $x'=(x_2,\ldots,x_D)$. A slice $h<t$ contains all layers through $q-h-1$, and a slice $h>t$ contains all layers through $q-h$. Thus the cutoffs outside the active slice are exactly
\[
 q-M,\ q-M+1,\ldots,q-1.
\]
Their total contribution to the rank minus one is $\sum_{j=q-M}^{q-1}F_j=C_1(q)$. Induction in the active slice gives the first identity.

For the second identity, assign each nonzero vertex to the earliest neighbor of lower weight. This neighbor is obtained by decreasing the last positive coordinate by one. If $z_G(y)$ is the number of vertices assigned to $y$, then for every nonempty prefix
\[
 |N_G[I_s]|=1+\sum_{y\in I_s}z_G(y).
\]
Indeed, a nonzero point first enters the closed neighborhood when its earliest such neighbor enters the prefix. We have
\[
 z_G(h,y')=z_P(y')+\1_{\{y'=0,\ h<M\}} .
\]
If $s_h$ is the size of slice $h$, summing over the nonempty slices gives
\[
 \Delta_G(s)=\sum_{h=0}^M\Delta_P(s_h)+1-\1_{\{s_M>0\}}.
\]
A nonempty slice ending after the full layer $j\ge0$ contributes $c_{j+1}$, even when it exhausts the slice. A negative cutoff gives an empty slice. The extra unit when $s_M=0$, equivalently $q<M$, supplies exactly the missing $c_0$ at cutoff $-1$. Consequently the contribution outside the active slice, including the correction, is
$\sum_{j=q-M}^{q-1}c_{j+1}=a_1(q)$. This proves the induction.
\end{proof}

\subsection{Simultaneous optimization}

Allow any $\alpha\ge0$ in the grid calculation. Let $\mathcal M_i$ be the set of indices maximizing $a_i(q)(1+\alpha)^{-q}$ over $q\ge0$.

\begin{theorem}\label{th:grid}
For arbitrary choices $h_i\in\mathcal M_i$ the height is
\begin{equation}\label{eq:gridpeak}
 \max_{1\le s\le |G|}\bigl(\Delta_G(s)-\alpha(s-1)\bigr)
   =\sum_{i=1}^D\bigl(a_i(h_i)-\alpha C_i(h_i)\bigr).
\end{equation}
The complete set of maximizing ranks is obtained by taking
\[
 q_i\in\mathcal M_i,\qquad 0\le q_i-q_{i+1}\le M_i,\qquad q_{D+1}=0,
\]
and using \eqref{eq:separate}. Taking all leftmost modes, or all rightmost modes, always works and gives the first or last maximizing rank, respectively.
\end{theorem}

The constraints on neighboring suffix sums matter. On $P_3\boxp P_6$ at zero tilt the first polynomial has a plateau from $1$ through $5$, and the second from $0$ through $4$. The pair $(5,0)$ asks for a first coordinate of $5$. The two left endpoints and the two right endpoints each give a feasible vertex.

\begin{proof}
The forward difference of $a_i(q)-\alpha C_i(q)$ is
$a_i(q+1)-(1+\alpha)a_i(q)$. Each tilted sequence is log-concave with interval support, as it is a convolution of finite geometric sequences. Its modes therefore give all maxima of $a_i(q)-\alpha C_i(q)$. Values beyond the support are nonpositive, whereas the value at zero is one.

We give the compatibility argument explicitly. For nonnegative sequences supported on finite integer intervals, write $u\preceq v$ if
\[
 u_jv_k\ge u_kv_j\quad(j<k).
\]
Both the leftmost and the rightmost mode of $v$ lie at least as far right as the corresponding mode of $u$. Indeed, a reversal of the two indices contradicts the displayed inequality, strictly on at least one of the two factors by the endpoint convention.

Convolution with a log-concave sequence $c$ of interval support preserves this order. The matrix $(c_{i-j})_{i,j\in\Z}$ has nonnegative minors of order two by the decreasing ratios of consecutive terms, with zeros handled by the interval support. Apply the two-row Cauchy--Binet identity to this matrix times the two columns $u,v$. Applying the same identity to a product of two such Toeplitz matrices proves the convolution assertion about log-concavity used above. Every sum involved is finite.

Let $e_m$ be the geometric sequence $(1,\eta,\ldots,\eta^{m-1})$ starting at zero, with $\eta=(1+\alpha)^{-1}$, and let $\tau$ shift a sequence one place to the right. Direct comparison gives
\[
 e_m\preceq e_{m+1}\preceq\tau e_m,\qquad
 \delta_0\preceq e_m\preceq\delta_{m-1},
\]
where $\delta_j$ is a unit mass. To pass from the tilted coefficients of $A_{i+1}$ to those of $A_i$, first extend $e_{M_{i+1}}$ by one term. Each extreme mode moves right by zero or one. Then convolve with $e_{M_i}$, moving each extreme mode right by between zero and $M_i-1$. The last polynomial has all its modes in $[0,M_D-1]$. This proves compatibility for both extreme choices. Now \eqref{eq:separate} attains the sum of the separate maxima. Equality requires each summand to attain its own maximum. The ranking assertion follows from monotonicity of $C_i$.
\end{proof}

\subsection{Cubes}

\begin{proof}[Proof of Theorem~\ref{th:size}]
On the cube, indexing from the right by $j=d-i+1$ gives $A_i(z)=(1+z)^{j-1}$. The ratio of successive tilted coefficients, at $h-1,h$, is $(j-h)/((1+\alpha)h)$. This gives precisely \eqref{eq:choice}. Consecutive $y_j$ differ by $1/(2+\alpha)$, strictly between zero and one. All rounded choices at consecutive indices differ by zero or one, even when one endpoint is integral. They therefore determine distinct words via their successive differences. Apply Theorem~\ref{th:grid}. When $\alpha=p/q$ is reduced, $y_j$ is integral exactly at multiples of $2q+p$.
\end{proof}

We record two local properties. The all-zero word adds $d+1$ points to the closed neighborhood. Every other word adds as many points as it has trailing zeros, by the parent rule of Proposition~\ref{prop:rank}. For $d\ge3$, $r_1=r_2=0$, $r_3=1$, and the final three bits are $100$. The next word in the same layer ends in $010$. Consequently
\begin{equation}\label{eq:jumps}
 b(s)-b(s-1)=2,\qquad b(s+1)-b(s)=1
 \quad(s\in\mS,\ d\ge3).
\end{equation}
For $d=1,2$ the only critical size is $1$, with initial jump $d+1$ and next jump $d-1$. Distinct critical sizes $s<t$ satisfy $b(t)-b(s)=\beta(t-s)\ge3$, since the left side is integral and $1<\beta<2$.

\subsection{Unequal path lengths at zero tilt}\label{sec:bw}

For a graph $G$, $\bw(G)$ is the smallest possible largest difference of labels on an edge, over bijections to $\{1,\ldots,|G|\}$. Write $\pw(G)$ for the pathwidth. By \cite[Corollary~2.6]{OS}, both equal $\max_s\Delta_G(s)$ on grids. The sequences in \eqref{eq:gen} are symmetric and log-concave. Hence
\begin{corollary}\label{cor:bw}
With $D_i=\deg A_i=\sum_{j\ge i}M_j-1$,
\begin{equation}\label{eq:bw}
 \bw(G)=\pw(G)=\sum_{i=1}^D [z^{\lfloor D_i/2\rfloor}]
                    [n_i-1]_z\prod_{j>i}[n_j]_z .
\end{equation}
\end{corollary}

For $P_3\boxp P_4\boxp P_5\boxp P_7$, the answer is $38+15+4+1=58$, from the central coefficients of $[2]_z[4]_z[5]_z[7]_z$, $[3]_z[5]_z[7]_z$, $[4]_z[7]_z$, and $[6]_z$. The formula specializes to the sum of central binomial coefficients for cubes. With all side lengths equal, multiplication by $[n_i-1]_z$ collects the central $n_i-1$ coefficients of the remaining power. This is the expression of Billera and Blanco \cite{BB}. The three-dimensional case was determined in \cite{OS}.

\section{Optimal sets and the count of transitions}\label{sec:count}

Two optimal sets need not be isometric in the projected cube. The graph relevant to the gate has one additional coordinate, and its symmetries identify the shapes needed here. In this section an orbit means an orbit under coordinate permutations and an even number of bit flips in $Q_{d+1}$. The group acts on each parity class and preserves the incidence relation between them.

\subsection{Rigidity at a right jump}

\begin{lemma}\label{lem:jump}
If $0\le a<2^d$ and $b(a+1)>b(a)$, every optimal $a$-set on either side of $Q_{d+1}$ lies in the orbit of the lifted simplicial prefix $I_a$. In particular every such set belongs to a nested chain of optimal sets from the empty set to the entire side.
\end{lemma}

\begin{proof}
Use the projection to $Q_d$, with $N$ in this proof denoting the closed neighborhood there. For an optimal $A$ of size $a$, put $H=N(A)$. Its inner set
\[
 H^-=\{x:N(\{x\})\subseteq H\}
\]
equals $A$, since an extra point would contradict the jump. By Räty's theorem \cite[Theorem~4]{Raty}, $|N(H)|=|N^2(I_a)|$. As $N(I_a)=I_{b(a)}$, the set $H$ is optimal at its own size. Also $|N(H^c)|=2^d-a$, the minimum, because $|K^-|\le a$ for every $K$ of size $b(a)$. Thus $H$ and its complement simultaneously minimize their respective first neighborhoods.

We describe why the classification of these sets in \cite[Theorems~2 and 3]{Raty} gives a single orbit in our graph. Up to isometry and taking a complement, the classified family consists of the layers through weight $r$ and the images of an initial part of layer $r+1$ under
\[
  T\longmapsto T\cup\{i\},
\]
where we identify words with their supports. The initial part has size at most $\binom{d-1}{r}$. Lift the prefix \emph{before} this map to the parity of $r+1$, placing the extra bit at position $0$. Interchange positions $0,i$ and flip both. In the projected set the lower layers are preserved as a family. Indeed, on a word of weight $r$ the extra bit is one, so the new $i$-bit is zero. Lower weights can increase by at most one. The operation on the lifted parity class is an involution, so the lower layers are mapped onto themselves. On layer $r+1$ the extra bit is zero and the new $i$-bit is one, as required.

The other lift follows by conjugating with a flip of the extra bit. Any projected cube isometry lifts to a parity-preserving isometry by adjusting that bit. Complementing a prefix gives a final segment, taken to a prefix of the complementary size by reversing all projected bits. Thus on its own side $H$ is in the orbit of $I_{b(a)}$. Taking the inner set on the opposite side commutes with the group action. The inner set of $I_{b(a)}$ is $I_a$, proving the assertion. Transport the entire chain by the same isometry.
\end{proof}

\subsection{The stabilizer of a critical set}

Fix $s\in\mS$ and $d\ge4$. Write $w=w_s$, $r=|w|_1$, $W=W_s$, $R=|W|_1$ and $D=d+1$. Use the parity class of $R$ for $V$, changing the identification by a flip of the extra bit if needed. The standard set $B$ consists of the layers of parity $R$ below $R$ and the first part of layer $R$ through $W$ in $Q_D$. To see this, if the first bit of $w$ is zero then $R=r$ and the words of projected weight $r-1$ lift to the first part of layer $r$ with extra bit one. If it is one then $R=r+1$ and the chosen words of projected weight $r$ all lift with extra bit one. This proves the description in both cases.

\begin{lemma}\label{lem:stab}
The stabilizer of $B$ consists of arbitrary permutations within the blocks $\mathcal L_s$. The number of optimal sets of size $s$ is
\[
 \frac{2^d(d+1)!}{\prod_{J\in\mathcal L_s}|J|!}.
\]
\end{lemma}

\begin{proof}
First we exclude bit flips. Let $h$ be the number of chosen words of weight $r$ in the projected prefix. For the lift of parity $r$, the excess of ones over zeros in the extra position equals
\[
 \sum_{\ell=0}^{r-1}(-1)^{r-1-\ell}\binom d\ell-h
   =\binom{d-1}{r-1}-h.
\]
The binomial coefficient counts the words of weight $r$ beginning with one. If $w$ begins with zero this excess is negative. If $w$ begins with one then $r\ge2$, since $r_3=1$ and $d\ge4$. The last word beginning with one would end in a one. Our word ends in $100$, so $h<\binom{d-1}{r-1}$. We use the opposite lift in this case, making the excess negative again. The frequency of ones is nonincreasing from left to right by closure under a leftward exchange in the last layer. Thus every coordinate has fewer than $s/2$ ones in $B$, and any flip would violate this condition.

To compare adjacent positions, the only possible discrepancy comes from pairs of words with bits $10$ and $01$, respectively, that straddle the cutoff. Equal bits of $W$ give no discrepancy. At a $10$ of $W$, the word $W$ itself witnesses a strict discrepancy. At a $01$ there is a discrepancy exactly if a one remains in the suffix. In that case move a remaining one into the trailing zeros to obtain a later suffix with the same weight. This puts the $01$ word outside and its $10$ partner inside. If there is no remaining one, the suffix is forced and both partners are included whenever the $10$ partner is included. Hence the last one merges with the preceding zero run. Such a run exists because $r_4=r_3=1$.

Within any equal-frequency block the adjacent transpositions preserve $B$, by the same exchange test. No permutation can cross a frequency drop. This gives the stabilizer. The parity-preserving group has order $2^d(d+1)!$, and Lemma~\ref{lem:jump} applies by \eqref{eq:jumps}.
\end{proof}

\subsection{Deletions and private neighbors}

A private neighbor of $y\in B$ is a vertex adjacent to $y$ and to no other member of $B$. Its count is the reduction in $|N(B)|$ when $y$ is removed.

\begin{lemma}\label{lem:flags}
For $d\ge4$ exactly $t_s$ members $y$ of $B$ have an optimal deletion $B\setminus\{y\}$. Each has two private neighbors. The stabilizer of $B$ acts transitively on the ordered choices of such a $y$ and one of its private neighbors.
\end{lemma}

\begin{proof}
Write the last word as a set of indices $W=P\cup\{D-2\}$, with $|P|=R-1$. Set $\ell=\max P$, with value zero for $P=\varnothing$. The merged block consists of $\ell+1,\ldots,D-2$.

No member below the top layer has a private neighbor. Indeed a neighbor of weight $j$ with $2\le j<R$ has at least two parents of weight $j-1$. A neighbor of weight zero has all available singletons, of which there are at least two. For $j=1$ there is the empty set and also a pair containing the specified coordinate. When $R=2$ all pairs containing the first coordinate are present, since $W$ starts with zero in that case. The same observations rule out private neighbors below any top-layer member. For $R=1$ the set consists of $s\ge3$ singletons, so the empty neighbor is again shared.

For a top-layer member $Y$, consider $Y\cup\{a\}$ with $a\notin Y$. If $a<\max Y$, replacing $\max Y$ by $a$ gives an earlier member. If the first $R-1$ entries of the increasing list of $Y$ precede the increasing list of $P$ lexicographically, even replacing its last entry by a larger $a$ gives another member. This leaves only
\[
 Y=P\cup\{j\},\qquad \ell<j\le D-2 .
\]
For these sets the two additions $a=D-1,D$ are private. Removing $j$ from the enlarged set gives a later last entry than in $W$, and removing an element of $P$ gives a later initial list. All other additions have an alternative parent in the prefix. The jump \eqref{eq:jumps} shows that precisely these deletions are optimal. Permuting the merged block and interchanging the last two coordinates are independent operations in the stabilizer.
\end{proof}

\begin{proposition}\label{prop:gates}
In every dimension each $\mG_s$ is a single orbit of oriented edges and has the count in Theorem~\ref{th:time}.
\end{proposition}

\begin{proof}
For $d\ge4$, the terminal vacant set $N(B)$ determines $B$ by the right jump. The transition then specifies the deleted point and the selected private neighbor uniquely. Multiply the orbit count in Lemma~\ref{lem:stab} by $2t_s$ and apply Lemma~\ref{lem:flags}.

For $d=3$ the critical sets are pairs at distance two in $Q_4$ on the given side. Their two neighborhoods overlap in exactly two vertices. There are $8\binom42/2=24$ pairs, two deletions and two private neighbors per deletion. Permutations of the differing coordinates and of the two common coordinates, together with even translations, give transitivity. For $d=2$ there are four singletons, each with three choices of last removal. For $d=1$ both singletons have the same neighborhood in $K_{2,2}$. There are just two distinct transitions, according to which of the two particles on $U$ is removed last. In both cases transitivity is immediate. The distinction between counting transitions and counting their descriptions in \cite[(1.7)]{HNT} matters in dimension one.
\end{proof}

\section{Separating the gates}\label{sec:cuts}

Use unnormalized reversible masses and edge conductances
\begin{equation}\label{eq:mu}
 \mu(A,F)=\bar\lambda^{|A|}\lambda^{-|F|},\qquad
 c(x,y)=\mu(x)q(x,y),
\end{equation}
where $q(x,y)$ is the transition rate. The mass at $u$ equals one. The conductance equals the mass of the endpoint containing the extra particle, since removal has rate one. Call the cost of the unoriented edge the value of
$H(A,F)=|F|-\beta|A|$ at that fuller endpoint. Its resistance is $\lambda^{H+o(1)}$. We call edges of cost below, at and above $\Gamma$ fast, critical and slow, respectively. All strict cost gaps at fixed parameters are bounded below by a positive constant.

Along the standard path, for $t=1,\ldots,n$ first vacate $N(I_t)\setminus N(I_{t-1})$ in an arbitrary order and then add the new particle of $I_t$. If removals occur, the last one has cost $g(t)$ and previous ones have cost at most $g(t)-1$. The addition has cost $g(t)-\alpha$. Thus the path uses exactly one gate transition for each maximum, and all its other edges are fast. It remains to exclude cheap bypasses.

\subsection{Cuts depending only on vacancies}

Fix $s\in\mS$ and abbreviate $b=b(s)$. Say that $F$ supports $j$ points if $N(A)\subseteq F$ for some $j$-set $A$. Say that $F$ is good if it contains the neighborhood of an optimal $(s-1)$-set. Goodness is increasing and is automatic at $s=1$. Define $\mathcal D_s$ by the following membership rules, independently of the present occupied set on $V$.
\begin{equation}\label{eq:cut}
\begin{array}{c|l}
 \text{vacancies} & \text{condition for membership in }\mathcal D_s \\ \hline
 |F|\ge b+1 & \text{always}\\
 |F|=b      & F\text{ supports }s\text{ points or is not good}\\
 |F|=b-1    & F\text{ is not good}\\
 |F|\le b-2 & \text{never}
\end{array}
\end{equation}

\begin{lemma}\label{lem:cuts}
The cut into $\mathcal D_s$ separates $u$ from $v$. Its edges of cost at most $\Gamma$ are precisely \eqref{eq:transition}, oriented into $\mathcal D_s$, each with resistance $R_s$. The cuts are nested and pairwise edge-disjoint.
\end{lemma}

\begin{proof}
Membership changes only on a move on $U$. Analyze the edge in the direction $F\to F'=F\cup\{z\}$, keeping the actual $A$ fixed. Its cost is $|F|-\beta|A|$.

If $|F|=b-2$, crossing requires $F'$ not good. This case is absent when $s=1$. Otherwise $b(s-1)=b-2$, so $|A|\le s-2$ and the cost is at least $\Gamma+\alpha$. If $|F|=b$, crossing requires that $F$ fail to support $s$ points. Then $|A|\le s-1$, and the cost is at least $\Gamma+1$.

Suppose $|F|=b-1$. We have $|A|\le s-1$, with equality necessary for cost at most $\Gamma$. If $F$ is good, the optimal $(s-1)$-set it supports must be $A$, since the union of two distinct such sets has size at least $s$. Goodness persists at $F'$, so a crossing requires that $F'$ support an $s$-set $B$. Such a $B$ is optimal and $F'=N(B)$. The right jump of \eqref{eq:jumps} forces $A\subset B$ by taking the union again. For $d=2$ the right jump still holds, and for $d=1$ the inclusion follows from $A=\varnothing$. This yields exactly the listed edges.

There is a possible change in the reverse direction in the table. If $F$ is not good but $F'$ is good and fails to support $s$ points, the optimal $(s-1)$-set supported by $F'$ must coincide with $A$ whenever $|A|=s-1$. This contradicts the failure of goodness at $F$. Thus all such reverse changes have strictly higher cost.

Conversely, every transition in \eqref{eq:transition} crosses the cut and has resistance $R_s$ by \eqref{eq:mu}. The claims at $u,v$ follow from their vacancy sets. Finally the jumps in $b$ between successive maxima are at least three, so the three possible starting vacancy counts for different cuts are disjoint and the regions are nested.
\end{proof}

\subsection{The symmetry quotient and effective resistance}

Write $\mathsf R$ for the effective resistance between $u$ and $v$. For aggregates of vertices in a common orbit, give the orbit the sum of their masses and use the sum of all conductances between two orbits. The symmetry group fixes $u,v$. By uniqueness the unit-voltage solution is constant on orbits, so the quotient preserves the effective resistance. The orbit process is itself a continuous-time Markov chain with these masses and conductances. In fact the total rate from a state to any given other orbit is independent of the representative. These observations hold also after deleting the slow edges, on the component containing the standard path.

\begin{proposition}\label{prop:R}
We have $\mathsf R\sim\mathcal R$. In the quotient after deletion of slow edges, the $k$ gates are bridges in series. The resistance inside each intervening region between the respective bridge endpoints, with $u,v$ as the outside endpoints, is $O(\lambda^{\Gamma-\epsilon})$ for some $\epsilon>0$.
\end{proposition}

\begin{proof}
For the lower bound, any unit flow from $u$ to $v$ has net flow one through each cut. Cauchy--Schwarz bounds the energy spent there below by the reciprocal of its total conductance. By Lemma~\ref{lem:cuts} this is
\[
 \left(\frac{m_s}{R_s}+O(\lambda^{-\Gamma-\epsilon})\right)^{-1}
     =(1+o(1))r(s).
\]
Here and below $\epsilon$ may be decreased to absorb subpower factors. The edge sets are disjoint, so the bounds add by the minimum-energy characterization of resistance.

The cuts are invariant under the group. By Proposition~\ref{prop:gates}, after slow edges are deleted each cut in the quotient has just one edge, of resistance $r(s)$. The projected standard path crosses all these bridges once in increasing order. Its remaining portions have bounded length and use only fast edges, whose quotient resistances are at most their original resistances. This gives the internal bounds and, by using just this path, the required upper bound in the original network as well.
\end{proof}

\section{The time spent outside the initial state}\label{sec:time}

A resistance estimate alone need not give the mean passage time. A region carrying large mass could trap the process after an unsuccessful excursion. We give the comparison with a growing optimal prefix, in the spirit of \cite{HNT}, to rule this out even at tied heights.

\begin{lemma}\label{lem:escape}
For some $\epsilon>0$, every $x\ne u,v$ has a path to $v$ whose sum of edge resistances is at most $\lambda^{\Gamma-\epsilon}/\mu(x)$ for all sufficiently large $\lambda$. Moreover the least positive $m$ with $b(m)-\beta m\le0$ exceeds every critical size.
\end{lemma}

\begin{proof}
The integer $m$ exists since $b(n)=n$. At $x=(A,F)$ some adjacent pair $i\in U,j\in V$ is vacant at both ends. Otherwise every edge has exactly one occupied endpoint, giving a pure state by connectivity. Translate a full optimal chain to start at $j$, still denoting it by $I_t$. Starting from $x$, build
\[
 (A\cup I_t,\ F\cup N(I_t)),\qquad 1\le t\le m,
\]
by vacating necessary neighbors and then adding the new vertex, skipping operations already performed.

Let $a=|A\cap I_t|<t$ and
$e_t=|F\cap N(I_t)|-\beta a$. If $a=0$, then $e_t\ge1$ because of $i$. Otherwise $F\cap N(I_t)$ contains the neighborhood of $A\cap I_t$, so $e_t\ge b(a)-\beta a>0$ by minimality of $m$. These gains are bounded away from zero. At a nontrivial step the new vertex is outside $A$, so $|A\cap I_{t-1}|=a$. Relative to $H(x)$, a removal has cost at most
\[
 b(t)-1-\beta(t-1)-e_t=g(t)-e_t ,
\]
and an addition has relative cost $g(t)-\alpha-e_t$. At the endpoint the height change is $b(m)-\beta m-e_m<0$. In particular the endpoint differs from $u$ since it includes $j$ on $V$. Repeat the construction until reaching $v$. The endpoint heights decrease strictly on a finite state space, and every edge has cost at most $H(x)+\Gamma$ minus a fixed positive gap. This proves the path estimate.

If $m$ were critical then $g(m)=b(m)-\beta m+\alpha\le\alpha$, which is impossible. If some $s\in\mS$ exceeded $m$, start at $(I_m,N(I_m))$ of height at most zero. On any path to $v$ the first increase to $b(s)$ vacancies occurs with at most $s-1$ occupied sites on $V$ and has cost at least $\Gamma$. This contradicts the path just constructed.
\end{proof}

\subsection{The isoperimetric hypotheses of den Hollander, Nardi and Taati}\label{sec:hyp}

For clarity we check the hypotheses of \cite[pp.~10--11]{HNT} individually. Their resettling size is $m$ by Lemma~\ref{lem:escape}. Fix any critical $s$ and take $\calA,\calB$ to be all optimal sets at sizes $s-1,s$. A progression changes one point at a time. An isoperimetric progression stays optimal at its current size. For the bounded progressions in (H4), the bound on every set $C$ is
\begin{equation}\label{eq:bounded}
 |N(C)|-\beta|C|\le\Gamma-\alpha.
\end{equation}

\begin{proposition}\label{prop:hyp}
With $\kappa=0$, (H6) holds in every dimension. Condition (H5) holds for $d=1$ and $d\ge3$, and fails for $d=2$ for every $\kappa$. With a nonempty resettling endpoint, (H4) holds in every dimension. Condition (H3) holds exactly when $|\mS|=1$.
\end{proposition}

\begin{proof}
At size $s-1$ the right jump is positive. At size $s$ it is positive except for $d=1$, where each singleton plainly extends. Lemma~\ref{lem:jump} therefore supplies the chains needed for (H6) with $\kappa=0$, as well as (H4)(a)--(c). It also gives each member of $\calB$ an optimal predecessor, as required by the construction in \cite[(1.9)--(1.11)]{HNT}. At $\kappa=0$ the middle condition of (H5) is empty. The first and last conditions follow from $\Delta(s)-\Delta(s-1)=1$ except for $d=2$, where the difference is $2$ and (H5)(c) fails independently of $\kappa$.

For (H4)(d), the endpoint of a bounded progression from $\varnothing$ with $|N(C)|\le\beta|C|$ and $|C|>0$ has size at least $m$. At the first visit to size $s$, \eqref{eq:bounded} forces optimality. At the preceding size $s-1$, for $d\ge3$ the excess above $b(s-1)$ is at most $1-\alpha<1$ by \eqref{eq:jumps}. It is a nonnegative integer and hence zero. For $d=1,2$ the predecessor is empty. This proves the required consecutive visit. The assertion about (H3) follows from Lemma~\ref{lem:escape}.
\end{proof}

The endpoint qualification is relevant to the wording of (H4)(d). The displayed inequality for its final set in \cite[p.~10]{HNT} also allows the empty set. If one includes the constant empty progression, the stated crossing condition fails trivially. The nonempty endpoint above is the one used for resettling. The resistance and time proofs here do not rely on that wording.

\subsection{The mean and the exponential limit}

\begin{proof}[Proof of the time assertions of Theorem~\ref{th:time}]
Let $h(x)=\Prob_x(T_u<T_v)$ with boundary values $1,0$. The expected time spent at $x$ before $T_v$, starting at $u$, equals
\begin{equation}\label{eq:green}
 G(u,x)=\mathsf R\,\mu(x)h(x).
\end{equation}
Indeed the occupation times divided by $\mu$ solve the unit-current equations with source $u$ and ground $v$, by balancing expected arrivals and departures using reversibility. The corresponding voltage is $\mathsf R h$.

In a unit electrical flow each edge carries absolute current at most one. Cut at any voltage strictly between those of its endpoints. All crossing currents flow in the same direction and sum to one. Summing voltage drops along the path in Lemma~\ref{lem:escape} gives
\[
 \mu(x)h(x)\le \lambda^{\Gamma-\epsilon}/\mathsf R=o(1)
 \quad(x\ne u,v).
\]
Since $\mu(u)=1$ and the space is fixed, \eqref{eq:green} gives $\E_u T_v\sim\mathsf R\sim\mathcal R$. The total time at $u$ before $T_v$ is exactly exponential with mean $\mathsf R$. Indeed it is a geometric sum of independent exponential holding times, with success on an excursion that reaches $v$ before returning to $u$. The remaining time has expectation $o(\mathsf R)$, which proves the limit.
\end{proof}

\section{The full sequence of gate crossings}\label{sec:word}

\begin{proof}[Proof of Theorem~\ref{th:word}]
For an oriented edge $(x,y)$ the expected number of traversals before $T_v$ is $G(u,x)q(x,y)=\mathsf R h(x)c(x,y)$, with zero departures from $v$. Consequently all slow edges together contribute at most
\[
 2\mathsf R\sum_{\{x,y\}\text{ slow}}c(x,y)=o(1)
\]
in expectation. Couple the chain to the chain without slow edges by using the same transition clocks up to the first suppressed move. With probability $1-o(1)$ their words agree.

In the quotient of the latter chain, delete the bridges temporarily and call the successive components $0,\ldots,k$. These contain $u$, the pairs of consecutive bridge endpoints, and $v$, in order. The component encountered after crossing bridge $i$ from the left is $i$. Let $e_i$ be the internal effective resistance between its left and right endpoints, zero when they coincide. By Proposition~\ref{prop:R}, $e_i=O(\lambda^{\Gamma-\epsilon})$.

In an interior component, stop at the first exit across either incident bridge. The exit probability to the right is the voltage with boundary values zero and one at the two exterior ends. The three resistances $\rho_i,e_i,\rho_{i+1}$ are in series for this calculation. The exit probabilities starting at the left and right interior ends are respectively
\[
 \frac{\rho_i}{\rho_i+e_i+\rho_{i+1}},\qquad
 \frac{\rho_i+e_i}{\rho_i+e_i+\rho_{i+1}} .
\]
Both differ from \eqref{eq:walk} by $O(\lambda^{-\epsilon/2})$ for large $\lambda$. At $0$ the only exit is forward. In the final component the probability of a return before reaching $v$ is $e_k/(e_k+\rho_k)$, with the same bound.

At any nonabsorbing state the approximating walk has probability at least $\lambda^{-o(1)}$ of finishing in at most $k$ more steps by always moving forward. Its expected length is therefore at most $\lambda^{o(1)}$. Couple its successive steps to the actual exit choices until the first discrepancy, using the strong Markov property at each crossing. The expected-length bound times the one-step error tends to zero, including the final stopping decision. This proves the total variation assertion for the entire word.

Finally the original process started at $u$ and the event specifying a word are invariant under the symmetry group. This group acts transitively on every oriented gate by Proposition~\ref{prop:gates}. Conditional uniformity follows at each specified occurrence, without any independence assertion.
\end{proof}

\subsection{The clock of repeated attempts}

The walk also describes how the waiting time is split among attempts. Let
$L_u(t)=\int_0^t\1_{\{X_a=u\}}\,da$ denote time spent at $u$ up to time $t$, with $X$ the configuration process. At each occurrence of $+1$ attach the increment of this clock since the previous occurrence, using time zero for the first one.

\begin{corollary}\label{cor:clock}
The joint law of the word and these marks is within $o(1)$ in total variation of the walk of Theorem~\ref{th:word} with independent exponential marks of mean $\rho_1$ at each $+1$. In this approximation the number of attempts is geometric on $\{1,2,\ldots\}$ with success probability $\rho_1/\mathcal R$. The actual $T_v$ differs from the sum of its clock marks by $o_{\Prob}(\mathcal R)$.
\end{corollary}

\begin{proof}
Use the same coupling and quotient as in Theorem~\ref{th:word}. The first sojourn in component zero ends by crossing the first bridge. Starting at $u$, the accumulated time at $u$ before this crossing is exponential of mean $e_0+\rho_1$. Indeed, ground the far end of the first bridge and use \eqref{eq:green} and the geometric-excursion argument. After a return across that bridge, the probability of crossing again before visiting $u$ is $e_0/(e_0+\rho_1)$ by the series law. Otherwise the clock starts afresh at $u$.

In the quotient every departure from component zero has the same destination, and every return has the same entrance point. Thus the strong Markov property separates these clock increments from the word. Conditional on the word, the first increment has the indicated exponential distribution and the subsequent ones independently have that law with an extra atom at zero of weight $e_0/(e_0+\rho_1)$. Each of these laws differs from an exponential of mean $\rho_1$ in total variation by $O(e_0/\rho_1)$, by integrating the absolute difference of the densities and adding the atom. Couple up to the first discrepancy as before. The expected length of the ideal word is $\lambda^{o(1)}$, so the accumulated error is $o(1)$.

The success probability in an attempt is the probability from $1$ of hitting $k$ before zero, which is $\rho_1/\mathcal R$ by the series voltage formula, also when $k=1$. After a failure the walk restarts at zero. On agreement with the deleted process, all time at $u$ has been recorded by the final $+1$. The remaining time outside $u$ in the original process has mean $o(\mathcal R)$ by the proof of Theorem~\ref{th:time}. This gives the last assertion.
\end{proof}

For $d=5$, $\alpha=1/2$ and $L=1$, an attempt succeeds with limiting probability $3/4$. Its waiting time on the initial-state clock, divided by $\lambda^{19/2}$, has limiting mean $1/3840$ in the marked walk. Thus the factor $4/3$ between the first-gate mean and the total mean counts the effect of repeated attempts.

\section{One parity class of an even torus}\label{sec:torus}

We next separate two problems on a product of even cycles. In the ordinary problem all vertices are available and the closed neighborhood is minimized. In the one-sided problem all selected vertices are on one parity class and we minimize their open neighborhood in the other class. Riordan \cite{Riordan} and Bezrukov and Leck \cite{BLT} treat the ordinary problem. The one-sided question for the even square torus was posed explicitly in \cite{MO}. The difference in the two formulas below is one binary coordinate.

Let $X$ be a product of cycles $C_{2m_1},\ldots,C_{2m_a}$, $m_i\ge2$, and paths $P_{l_1},\ldots,P_{l_b}$, $l_j\ge2$. Replace each $C_{2m}$ by $P_2\boxp P_m$, retaining the paths, and sort the lengths to obtain a grid $G^+$. If a binary factor is present, delete one such factor to form $G^-$. An empty product means one vertex. Let $b_X(s)$ denote the minimum open neighborhood size on the other side of $X$ for a set of $s$ vertices on a specified side.

\begin{theorem}\label{th:torus}
For ordinary closed neighborhoods on $X$ the minimum is $s+\Delta_{G^+}(s)$. Whenever $G^-$ is defined, on either parity class one has
\begin{equation}\label{eq:torus}
 b_X(s)=s+\Delta_{G^-}(s)\qquad (0\le s\le |X|/2).
\end{equation}
There are orders on the two classes such that every prefix is minimizing and its neighborhood is a prefix of the opposite order. An ordinary minimizing order with the same neighborhood property exists as well.
\end{theorem}

\begin{proof}
First compare $C_{2m}$ with its ladder $P_2\boxp P_m$. In row order $r=0,\ldots,m-1$ list the cycle vertices of the two parities as
\[
 \begin{array}{ll}
  \text{even:}&0,\,2,\,-2,\,4,\,-4,\ldots,\\
  \text{odd:}&1,\,-1,\,3,\,-3,\,5,\ldots
 \end{array}
 \qquad(\bmod\,2m),
\]
stopping after $m$ entries in each row list. Put a vertex of parity $e$ in row $r$ at ladder position $((e-r)\bmod 2,r)$. The cycle is a spanning subgraph. Indeed the neighbors have the opposite parity and lie in the adjacent rows at interior rows, and in the same and the adjacent row at the ends. In both graphs a nonempty prefix of length $h$ on one side sees the first $\min(m,h+1)$ vertices on the other side. This is minimal already for the cycle. Contracting the description to the circular order of the $m$ sites of a parity, the neighbors correspond to the incident gaps. A nonempty proper set of $h$ sites meets at least $h+1$ gaps. Use zero as the minimum for $h=0$.

Now consider a product $C_{2m}\boxp Y$ and a set on one class. Write $S_y$ for its slice over $y\in Y$. Its neighborhood in the fiber over $y$ is
\[
 N_{C_{2m}}(S_y)\ \cup\ \bigcup_{y'\sim y} S_{y'} .
\]
Each term lies in the same parity list. Replace every $S_y$ by the prefix of its size, now in the ladder. The size of the new union is the maximum of the minimum size of the first term and the sizes of the other terms. This is at most the old union size. The one-sided minimum on the ladder product is therefore at most the one on the cycle product. The spanning inclusion gives the reverse bound. Applying this to one factor at a time preserves the minima at every size.

On $P_2\boxp G^-$, projection of either parity class onto $G^-$ identifies the open neighborhood on the other side with the closed neighborhood in $G^-$. Thus the same simplicial order on both projected copies works. Under the spanning inclusion any neighborhood of such a prefix in $X$ is a subset of the one in the ladder product, and the cardinality is already minimal. It is therefore the very same prefix. This proves the simultaneous assertion.

Finally apply the one-sided statement to $P_2\boxp X$ and project away the added factor. This yields the ordinary statement on $X$.
\end{proof}

For example the one-sided problem on $C_{2m}\boxp C_{2l}$ uses $P_2\boxp P_m\boxp P_l$. The ordinary problem uses $P_2\boxp P_2\boxp P_m\boxp P_l$. Both formulas hold through volumes where growth winds around a cycle.

\subsection{Time exponents on even tori}

\begin{corollary}\label{cor:torus}
On a fixed product $X$ of one or more even cycles, use the rates \eqref{eq:scale}. For the hard-core process with activities on the two classes use $G=G^-$. For the two-species process on $X$ use $G=G^+$. In both cases
\[
 \E_u T_v=\lambda^{\Gamma_G+o(1)},\qquad
 T_v/\E_u T_v\ \xrightarrow{\ \mathrm{law}\ }\ \Exp(1),
\]
where $\Gamma_G$ and all the maximizing sizes are given by Theorem~\ref{th:grid}.
\end{corollary}

\begin{proof}
The two-species process uses the graph $P_2\boxp X$, since $X$ is bipartite. Both graphs have equal class sizes and automorphisms transitive on each class. By Theorem~\ref{th:torus}, a complete nested order can therefore start at any prescribed site. This verifies (H0)--(H2) of \cite{HNT}. Applying their Theorems~1.1 and 1.2 gives the assertions. Equivalently the standard path bounds resistance above on this scale, and the first increase to $b_X(s)$ vacancies for a maximizing $s$ gives a cut with all costs at least $\Gamma_G$. The proof of Lemma~\ref{lem:escape} and \eqref{eq:green} then applies.
\end{proof}

The assertion here concerns exponents and the exponential law. The exact multiplicities and crossing laws in Theorems~\ref{th:time} and \ref{th:word} use the cube classification.

\section{Antibandwidth and hunting}\label{sec:ab}

The antibandwidth $\ab(X)$ is the maximum, over bijective labelings by $1,\ldots,|X|$, of the smallest absolute difference along an edge. For earlier results in the literature on two-dimensional meshes, tori and hypercubes see \cite{Ras,Wang}. We give a direct argument that uses just one central maximizing size of the one-sided profile. It allows the two color classes to be interleaved arbitrarily in a competing labeling.

\begin{lemma}\label{lem:word}
In a word of length $2n$ with $n$ copies of each of two colors, let $1\le k\le n$ and let $s$ be an integer with $k/4\le s\le 3k/4$. There are $s$ occurrences of one color and $k-s$ of the other such that every distance between selected occurrences of opposite colors is less than $k$.
\end{lemma}

\begin{proof}
Name the less frequent color in the first $k$ letters red, breaking a tie arbitrarily. Let $F(i),H(i)$ be the red and blue counts through position $i$. Put $a=F(k)\le k/2$. Choose $i$ minimizing $D(i)=F(i)-H(i+k)$ on $0\le i\le2n-k$. For $j$ in the same range consider
\[
 v=F(j+k)-F(i),\qquad u=H(i+k)-H(j).
\]
Then $v+u=k+D(j)-D(i)\ge k$. As $j$ increases, $v$ takes every integer from $a-F(i)$ to $n-F(i)$. The first endpoint is at most $k/2$. The last is at least $k-a\ge k/2$ since $D(i)\le D(0)=a-k$. This interval has length $n-a\ge k/2$. It contains at least one of $s,k-s$, which straddle the point $k/2$ and differ by at most $k/2$.

At such a $j$, both counts are positive. Take the red occurrences in $(i,j+k]$ and the blue occurrences in $(j,i+k]$, discarding any excess blue occurrences. Every selected opposite-color pair is at distance at most $k-1$ in either direction.
\end{proof}

\begin{theorem}\label{th:ab}
For any $X$ in Theorem~\ref{th:torus} with $G^-$ defined, write $n=|X|/2$ and $h=\max_s\Delta_{G^-}(s)$, explicitly given by \eqref{eq:bw}. Then
\begin{equation}\label{eq:antiband}
 \ab(X)=n-h .
\end{equation}
\end{theorem}

\begin{proof}
Write the two orders in Theorem~\ref{th:torus} as $v_1,\ldots,v_n$ and $u_1,\ldots,u_n$. Give labels in order $v_n,\ldots,v_1,u_n,\ldots,u_1$. An edge $v_i u_j$ has $j\le i+h$, so its separation is $n+i-j\ge n-h$.

The case $n=1$ is immediate. For $n\ge2$ set $k=n-h+1\le n$. We show that some maximizing size $s$ lies in $[k/4,3k/4]$. Apply the notation of Section~\ref{sec:grid} to $G^-$. In each $A_i$ choose either nearest integer to $D_i/2$, using both choices when $D_i$ is odd. They are modes at zero tilt. All these roundings are compatible. Before rounding, adjacent differences are $M_i/2$ for $i<D$. If $M_i=1$, one of the two centers is an integer and the other a half-integer. For $M_i\ge2$ the error is at most one. The last coordinate also lies in its allowed interval.

Let $s_-,s_+$ be the ranks from rounding all centers down and all up. By symmetry in each coefficient sequence,
\[
 s_-+s_+=2+\sum_i(A_i(1)-\max a_i)=n+1-h=k ,
\]
where $\sum_i A_i(1)=n-1$ by telescoping. Change one rounding at a time from down to up. Each positive step in rank equals a central coefficient. These steps are at most $k/2$. Indeed $h\le n/n_D\le n/2$ by ordering the grid in consecutive slices perpendicular to its longest side, with identical orders within the slices. For $i<D$, after omitting the last factor in $A_i$, the sum of the remaining coefficients bounds any coefficient of $A_i$, giving
\[
 \max a_i\le(n_i-1)\prod_{i<j<D}n_j
          \le n\,\frac{n_i-1}{n_i n_D}\le n/4.
\]
The last polynomial contributes one, and $k\ge2$. A sequence of these ranks straddling $k/2$ must meet the claimed interval.

If a labeling had all edge differences at least $k$, apply Lemma~\ref{lem:word} to its sequence of parity classes. The selected $s$ vertices on one side would avoid $k-s$ vertices on the other. They have at least $s+h$ neighbors, but only $n-(k-s)=s+h-1$ positions are available. This proves the upper bound.
\end{proof}

The assumption on the factors in Theorem~\ref{th:ab} includes every product of even cycles and every grid with a binary factor. The same direct restriction of simplicial order to one parity class can fail on longer paths. On $P_4\boxp P_4$, the first six even vertices in that order have eight neighbors. Omitting the two even neighbors of an odd corner gives six even vertices with only seven neighbors.

\subsection{Odd factors and the three prism questions}\label{sec:prisms}

Liu, Wang and Chang \cite[Section~5]{LWC} asked for the remaining generalized prisms $P_l\boxp C_c$ with even $c$ and $l<c$, those with odd $c$ and $l>c$, and the nonsquare tori $C_a\boxp C_b$. The even case uses the preceding upper bound. For odd $c$ the lower bound of \cite[Theorem~3]{LWC} for prisms is already sharp, by counting independent sets one cycle at a time. We give a common construction which includes unequal odd cycles in a product.

\begin{proposition}\label{prop:odd}
Let $X$ be a product of paths and cycles with at least one odd cycle factor. Let $q=2t+1$ be the shortest odd factor length, and $B=|X|/q$. If $q$ occurs once then $\ab(X)=tB$. If it occurs exactly twice then $\ab(X)=tB-1$.
\end{proposition}

\begin{proof}
For any labeling of minimum separation $k$, each interval of $k$ consecutive labels is independent. Each of the $B$ disjoint fibers of a shortest odd factor contains at most $t$ points of this interval, so $k\le tB$. If equality holds, moving the interval by one position replaces a vertex by one in the very same fiber, since every fiber is full to this bound. In the presence of two shortest odd factors, it must also be in the same fiber of the second direction. The two fibers meet in just the departing vertex, which is impossible.

Write $Y$ for the product of the remaining factors after all copies of $C_q$ have been removed. We need a map $\phi:Y\to\Z/q\Z$ taking neighbors to values differing by $1$ or $-1$, together with an order that increases on every step of $+1$ modulo $q$. For each path and even cycle use a two-coloring by $0,1$. For a longer odd cycle of length $c$, go around it taking $(c+q)/2$ steps of $+1$ and then $(c-q)/2$ steps of $-1$. This closes modulo $q$. Orient each edge from its smaller to its larger value in the sense of a $+1$ step. Both directions around the longer cycle occur, so there is no directed cycle. Sum the maps modulo $q$ and order the product by a sum of topological ranks, breaking ties arbitrarily. Denote the resulting zero-based index by $p(y)$. When $Y$ is a point, both maps are zero.

Write $[z]_q^{\rm res}$ for the least nonnegative residue of an integer modulo $q$. With just one shortest factor use the zero-based labels
\[
 f(x,y)=B[t(x+\phi(y))]_q^{\rm res}+p(y),
 \qquad x\in\Z/q\Z .
\]
With two copies use
\[
 f(x,e,y)=B[t(x+e+\phi(y))]_q^{\rm res}
                   +q\,p(y)+q-1-e,
 \qquad 0\le e<q .
\]
In either case, for fixed remaining coordinates the block index runs through all residues as $x$ varies, since $\gcd(t,q)=1$. The offsets fill each block bijectively.

Orient any edge to increase the argument inside the parentheses by one modulo $q$. The block index changes by $t$ or $-(t+1)$. In the latter case the absolute label difference is at least $(t+1)B-(B-1)=tB+1$. In the former the offset never decreases in the first construction. In the second construction it can decrease only by one on a step of the $e$-coordinate, whose wrap instead increases the offset. This gives both lower bounds.
\end{proof}

\begin{corollary}\label{cor:prisms}
For $l\ge2$ and $c\ge3$,
\[
 \ab(P_l\boxp C_c)=
 \begin{cases}
 lc/2-\min\{l,c/2\},& c\text{ even},\\
 l(c-1)/2,&c\text{ odd}.
 \end{cases}
\]
For $a,b\ge3$ the value on $C_a\boxp C_b$ is
\[
 \begin{cases}
 ab/2-\min\{a,b\},&a,b\text{ even},\\
 ab(q-1)/(2q),&\text{the shortest odd length }q\text{ occurs once},\\
 a(a-1)/2-1,& a=b\text{ odd}.
 \end{cases}
\]
These give all three ranges asked for in \cite[Section~5]{LWC}.
\end{corollary}

\begin{proof}
The odd cases follow from Proposition~\ref{prop:odd}. In the even prism $G^-=P_l\boxp P_{c/2}$ has width $\min\{l,c/2\}$. For $a=2m\le b=2n$ the reduced grid is $P_2\boxp P_m\boxp P_n$. Its three central coefficients in \eqref{eq:bw} are $m,m-1,1$. Use Theorem~\ref{th:ab}. The two square-torus values agree with \cite{Ras}.
\end{proof}

\subsection{The hunter number}

In the invisible-rabbit game, the hunters shoot a prescribed set each round, and an uncaught rabbit must move to a neighbor. The minimum number of shots per round guaranteeing capture is $\operatorname{Hun}(X)$. Isoperimetric nesting gives the following application of \cite[Theorem~16 in the preprint]{BG}.
\begin{corollary}\label{cor:hun}
With $n,h$ as in Theorem~\ref{th:ab},
\[
 \operatorname{Hun}(X)=h+1,\qquad
 \operatorname{Hun}(X)+\ab(X)=n+1.
\]
\end{corollary}
\begin{proof}
If $b_X(s)=s+h$ with $s>0$, then $h$ shots leave at least $s$ candidates whenever a side has at least $s+h$ candidates. Their next neighborhood again has at least $s+h$ points. Conversely, starting from a full side, shoot the last $h+1$ candidates of the current prefix, or the entire prefix if shorter. The next candidate set is a prefix shorter by at least one unless capture has occurred. With unknown initial parity, first run the strategy for one starting side, then start from the full possible current side for the other initial parity. This proves the first equality. The second follows from \eqref{eq:antiband}.
\end{proof}

\section{Finite checks}\label{sec:checks}

The accompanying Python programs use integer counts and rational comparisons. They are supplementary checks. The arguments above do not depend on enumeration.

For the cube, compute the full boundary sequence by assigning every word other than zero to its first parent. On the upper hull of the points $(s,\Delta(s))$, retain collinear points and test every slope in $(0,1)$ at which a tie occurs as well as a midpoint in every intervening interval. Up to dimension $19$, the resulting $259$ dimension--slope tests gave all $443$ predicted maximizing ranks. A separate subset enumeration compares the optimal sets, deletions and transitions through dimension five at $\alpha=1/2$, with a slice check in dimension six.

For a check independent of the gate geometry, enumerate every independent set of $Q_{d+1}$ and every single removal. At $\alpha=1/2$, contract edges of cost strictly below the peak and discard edges of cost strictly above it. The last column counts critical edges directly joining the two terminal components. Removing them leaves no path between the components using the remaining critical edges.
\begin{center}
\begin{tabular}{r@{\qquad}r@{\qquad}r@{\qquad}r@{\qquad}r}
\hline
$d$ & states & edges & at peak cost & direct edges\\
\hline
1&7&8&2&2\\
2&35&72&12&12\\
3&743&2,832&296&96\\
4&254,475&1,844,896&145,424&960\\
\hline
\end{tabular}
\end{center}
In particular, counting all edges at the peak cost gives a different quantity from counting the gate.

For grids we compare the union of actual neighborhoods with \eqref{eq:separate}, then compare all maximizing positions with the compatible modes. There are $506$ side lists and $7,848$ tilt tests, including rational equality cases. The torus tests use the original modular adjacencies and the explicit row relabeling, on $61$ one-sided and $44$ ordinary examples. At volumes up to $18$ the programs also minimize by direct subset enumeration. An independent search through labelings checks the sharp separations of thirteen small products. The odd-factor constructions were checked on $300$ products. The two-color interval argument was tested on $58,283$ word and length pairs.

\section*{Acknowledgment}
I asked that the research focus on questions explicitly posed in the literature, that existing results be checked before a new claim is made, and that the argument be pursued beyond isolated examples. Astra, an AI assistant from OpenAI, identified the problems, developed the proofs, wrote and ran the verification programs, and drafted this paper.

\end{document}